\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Tate conjecture for powers of K3 surfaces}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Tate conjecture for all powers of K3 surfaces of geometric Picard number 16},
  pdfkeywords={K3 surfaces, Tate conjecture, Frobenius, Kuga-Satake correspondence, Clifford algebra}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\prim}{\mathrm{prim}}

\newcommand{\e}{\mathrm e}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Id}{\operatorname{id}}
\newcommand{\Tate}{\mathsf T}
\newcommand{\Parshin}{\mathsf P}
\newcommand{\Beilinson}{\mathsf B}
\allowdisplaybreaks[2]
\begin{document}
\title{The Tate conjecture for all powers of K3 surfaces of geometric Picard number 16}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $X$ be a K3 surface over a finite field of arbitrary characteristic with geometric Picard number $16$. We prove the Tate conjecture in every codimension on every power of $X$, both in $\ell$-adic and in crystalline cohomology. Ito, Ito and Koshikawa established the result for neat K3 surfaces. We show that neatness fails precisely when the stable Frobenius field is sextic and contains an imaginary quadratic field in which the characteristic is nonsplit. In this case the height is two, and two alternating cubic classes suffice in addition to classes on the square. On a suitable CM lift the corresponding determinant lines have Hodge types $(4,2)$ and $(2,4)$. We specialize algebraic Clifford correspondences and use Tate's isogeny theorem on the reduction to prove algebraicity of the two classes. For $p\geq5$ we characterize the sextic fields that occur in the exceptional case. We construct an elliptic surface over $\F_2$ and a double plane over $\F_9$, completing the proof that nonneat examples of Picard number sixteen exist in every characteristic.
\end{abstract}



\section{Introduction}\label{sec:intro}
The Tate conjecture is known for the square of every K3 surface over a finite field. How far does this determine the Tate classes on higher powers? A first obstruction occurs in transcendental dimension six. In that dimension there are surfaces for which the cube has Tate classes that cannot be obtained from classes on the square by products and permutations. We determine when this happens and prove the algebraicity of the additional classes.

Let $k=\F_q$ have characteristic $p$. For a smooth projective variety $Y/k$, let $F$ denote geometric Frobenius on its $\ell$-adic cohomology, with the indicated Tate twist. On $H^2(1)$ this is the pullback by the $q$-power Frobenius morphism divided by $q$. Write $\Tate(Y)$ for the surjectivity of
\begin{equation}\label{eq:tate}
 \cl_\ell:\CH^c(Y)_{\Q}\otimes_{\Q}\Q_\ell
 \longrightarrow H^{2c}_{\et}(Y_{\bar k},\Q_\ell(c))^{F=1}
\end{equation}
in every codimension $c$, for every $\ell\ne p$, and after every finite extension of $k$. All cycles and correspondences have rational coefficients, with scalar extension where indicated. We write $\rho(X)$ for the geometric Picard number.

\begin{theorem}[Main theorem]\label{thm:main}
Let $X$ be a K3 surface over a finite field of arbitrary characteristic with $\rho(X)=16$. Then $\Tate(X^m)$ holds for every $m\geq1$. The crystalline cycle map is also surjective onto the Tate classes in every codimension on every $X^m$ over every finite extension of $k$.
\end{theorem}

The lifting method for finite-height K3 surfaces goes back to Nygaard and Ogus \cite{NygaardOgus}. Ito, Ito and Koshikawa proved the Tate conjecture for the square of an arbitrary K3 surface over a finite field, including in characteristics two and three \cite[Theorem 10.1]{IIK}. Yang gave a geometric proof in characteristic at least five \cite{Yang}. For ordinary K3 surfaces, Zarhin proved the conjecture on all powers \cite{Zarhin}.

To describe the scope of the square theorem, set
\[
 V_\ell=H^2_{\et}(X_{\bar k},\Q_\ell)_{\tr}(1),\qquad
 I_n=(V_\ell^{\otimes n})^{F=1}.
\]
The transcendental part is the orthogonal complement of the geometric N\'eron--Severi space. We replace $k$ by a finite extension over which the divisor classes are defined and the group generated by the eigenvalues on $V_\ell$ is torsion-free. We call such an extension \emph{stable} (Section~\ref{sec:arithmetic}). Choose one representative from each distinct reciprocal pair of eigenvalues after this extension. The surface is \emph{neat} in the sense of Ito, Ito and Koshikawa \cite[Definition 5.1 and Remark 5.2]{IIK25} if these representatives are multiplicatively independent.

Ito, Ito and Koshikawa proved the Tate conjecture, including its crystalline form, for all powers of neat K3 surfaces \cite[Proposition 5.3]{IIK25}, following the regularity criterion of Milne \cite[Theorem 5.4(a)]{Milne}. This covers every K3 surface over a finite field with $\rho(X)\geq18$ \cite[Proposition 5.7]{IIK25}. Their Example~5.10 constructs nonneat surfaces with $\rho(X)=16$ and height two in every characteristic at least five. The distinction between irreducibility and multiplicative independence had already been stressed by Yu and Yui \cite[Remark 3.7]{YuYui}, following Zarhin. In the nonneat examples the square theorem leaves open the algebraicity of the extra Tate classes on the cube.

\begin{theorem}[Generators in transcendental dimension six]\label{thm:generators}
Suppose $\rho(X)=16$ and work over a stable field. Let $E=\Q(\alpha)$ for any eigenvalue $\alpha$ on $V_\ell$. The surface is nonneat if and only if $[E:\Q]=6$ and $E$ contains an imaginary quadratic field $K$ in which $p$ is nonsplit.

In the neat case the spaces $I_n$ are generated by $I_2$ under tensor products, permutations and linear combinations. In the nonneat case the formal Brauer height is two, the stable Frobenius polynomial is irreducible, and representatives can be chosen with $\alpha_1\alpha_2\alpha_3=1$. Then
\[
 \dim_{\Q_\ell} I_3=12,\qquad
 \dim_{\Q_\ell}(\textstyle\bigwedge^3 V_\ell)^{F=1}=2.
\]
The alternating cubic classes are algebraic. Their images under algebraic correspondences span $I_3$, and $I_2$ and $I_3$ generate all $I_n$ by the operations above. In both cases $I_0=\Q_\ell$ is generated by the empty tensor.
\end{theorem}

\paragraph{The two exceptional classes.}
The relation in Theorem~\ref{thm:generators} is a relative norm from $E$ to $K$. On a Picard-preserving CM lift carrying the $E$-action, let $T$ be the untwisted transcendental Hodge structure. The two embeddings of $K$ give a splitting $T_{\C}=T_\tau\oplus T_{\bar\tau}$ into three-dimensional spaces. The two invariant lines in the exterior cube correspond to $\det T_\tau$ and $\det T_{\bar\tau}$. Before twisting, these have types $(4,2)$ and $(2,4)$, so their span has no Hodge classes of type $(3,3)$. This explains why the Hodge conjecture for powers of the lift alone does not supply the required cycles on the reduction.

The same quadratic action puts the cup-product form of $T$ in the range of Floccari's theorem on algebraic Kuga--Satake correspondences \cite[Theorem 5.11(i)]{Floccari}. We use the standard Kuga--Satake map to construct a pair of algebraic correspondences between the exterior cube and endomorphisms of first cohomology. We specialize the correspondences. The resulting endomorphisms attached to invariant classes commute with Frobenius and are algebraic by Tate's isogeny theorem \cite{Tate}. The return correspondence gives the two classes on $X^3$.

\paragraph{Scope and precedents.}
Theorem~\ref{thm:exterior} gives this transfer in every exterior degree whenever a rank-preserving lift has algebraic standard Kuga--Satake correspondence. Varesco \cite[Theorems 0.1 and 0.2]{Varesco} studied determinant Hodge tensors in K3 families of generic Picard number sixteen, and Floccari \cite{Floccari2024,Floccari} established algebraicity of the Kuga--Satake correspondence on the relevant families. The characteristic-zero exterior embedding and the existence of an algebraic left inverse on cohomology appear in \cite[Proposition 2.1]{CliffordNote}. We give a direct trace formula for a retraction in the full primitive Clifford model, prove potential good reduction for the descended realization and use the specialized retraction over finite fields.

One could alternatively combine the degree-one retraction with a Tate theorem for all powers of abelian varieties, as discussed by Milne \cite[Theorem 3.1]{Milne2026} in connection with the recent work on CM abelian varieties \cite{OpenAICM,VanHoftenSempliner}. Our argument uses only the classical isogeny theorem on the abelian side.

\paragraph{Prescribing the root field.}
The classification also leads to a realization question. Fix a sextic CM field $E$ with maximal totally real subfield $E^+$ and fix a prime $p$. Can $E$ occur as the stable Frobenius field in the nonneat case over some finite field of characteristic $p$? For $p\geq5$, Theorem~\ref{thm:local} gives an affirmative answer exactly when $E$ contains an imaginary quadratic field $K$ such that
\[
 K_p=K\otimes_{\Q}\Q_p\ \text{is a field},\qquad
 E^+\otimes_{\Q}\Q_p\simeq \Q_p\times K_p.
\]
This criterion includes ramified primes. It builds on Zarhin's construction for abelian threefolds \cite[Section 7]{Zarhin2015} and \cite[Example 5.10]{IIK25}. The condition is necessary in every characteristic. For a fixed $E$ the set of primes of occurrence is either empty or of density $1/4$ (Corollary~\ref{cor:density}).

At $p=2,3$ we give explicit equations for particular fields. In both examples the exceptional cubic classes appear over a quadratic extension, and a twist makes them invariant over the original field. Together with \cite[Example 5.10]{IIK25} these examples prove existence in every characteristic (Corollary~\ref{cor:allp}).

Sections~\ref{sec:arithmetic} and~\ref{sec:tensors} classify the relations and reduce the Tate problem to two alternating classes. Sections~\ref{sec:clifford} and~\ref{sec:mainproof} prove the transfer and the main theorems. Section~\ref{sec:example} treats the realization question and the examples. Section~\ref{sec:motives} records the conditional consequences for rational equivalence and higher $K$-theory.

\section{Stable Frobenius and its relation lattice}\label{sec:arithmetic}
\subsection{Finite extensions and the transcendental spectrum}
For a K3 surface $X/k$ the Tate conjecture for divisors, together with Frobenius semisimplicity (see \cite[Corollary 1.10]{DeligneK3}), identifies the geometric algebraic subspace of $H^2_{\et}(X_{\bar k},\Q_\ell(1))$ with the sum of the root-of-unity eigenspaces. The geometric N\'eron--Severi space has nondegenerate intersection form. Consequently $V_\ell$ is nondegenerate and has no root-of-unity eigenvalue.

We shall repeatedly replace $k$ by a finite extension. To see why this suffices for Tate surjectivity, suppose that $k'/k$ has degree $N$ and an $F$-invariant class $z$ is represented by a cycle on $Y_{k'}$. The pushforward to $Y$ has class $Nz$. Dividing by $N$ gives a cycle over $k$. The same argument works over any specified finite extension of the original field.

A single extension suffices both to define all geometric N\'eron--Severi classes and to remove all torsion relations in the transcendental spectrum. Indeed the multiplicative group generated by its finitely many eigenvalues is finitely generated, hence has finite torsion subgroup. If $N$ is divisible by its exponent and by an extension degree over which all geometric divisor classes are defined, the group generated by the $N$th powers of these eigenvalues is torsion-free, and the divisor classes are defined over $\F_{q^N}$. The new eigenvalues may coincide, so multiplicities must be recomputed after this extension. In what follows such a field is called \emph{stable}. Further extensions do not introduce new multiplicative relations or identify distinct stabilized roots. In particular, for a stable root $\alpha$ and every $j\geq1$, $\Q(\alpha^j)=\Q(\alpha)$ because distinct conjugates have distinct $j$th powers.

We recall the standard arithmetic description of the transcendental Frobenius polynomial for a finite-height K3 surface (see \cite[Theorem 1]{Taelman}, \cite[Sections 2--3]{YuYui}, and \cite[Condition 1.1]{Ito}). Let $h$ denote the height of its formal Brauer group. In the stable situation the characteristic polynomial of $F$ on $V_\ell$ has the form
\begin{equation}\label{eq:polynomial}
 Q_X(t)^e,\qquad Q_X(t)\in\Q[t]\text{ monic irreducible},\qquad \deg Q_X=2r.
\end{equation}
The polynomial does not depend on $\ell$. Frobenius is semisimple, the root field $E=\Q(\alpha)$ is CM, and complex conjugation sends $\alpha$ to $\alpha^{-1}$. All roots have complex absolute value one at every archimedean embedding, and are units at every finite place not above $p$. The normalized $p$-adic slopes, counted with their multiplicities in $V_\ell$, belong to $\{-1/h,0,1/h\}$, with exactly $h$ occurrences of each nonzero slope. The factor of $Q_X$ whose roots have negative $p$-adic slope is irreducible over $\Q_p$. Thus $E$ has exactly one place with negative valuation of $\alpha$ and exactly one with positive valuation. They are exchanged by complex conjugation. In particular,
\begin{equation}\label{eq:he}
 e\mid h,\qquad er=\frac{22-\rho(X)}2,\qquad h\leq er.
\end{equation}
The last inequality follows also from the height--Picard-rank bound. A surface with geometric Picard number sixteen is of finite height, since a supersingular K3 surface over a finite field has geometric Picard number twenty-two by the divisor Tate theorem.

\subsection{Relations detected by valuations}
Choose representatives $\alpha_1,\dots,\alpha_r$ for the distinct reciprocal pairs $\{\alpha_i,\alpha_i^{-1}\}$ of roots of $Q_X$. Fix a normal splitting field $L/\Q$. Write $\mu_\infty$ for the group of all roots of unity. Define
\begin{equation}\label{eq:lattice}
 \mathcal R_X=\left\{u=(u_i)\in\Z^r:\prod_{i=1}^r\alpha_i^{u_i}\in\mu_\infty\right\}.
\end{equation}
Over a stable field the monomial in \eqref{eq:lattice} is necessarily one. In the notation of \cite[Definition 5.1]{IIK25}, $d(X)=r$ and $\operatorname{rank}\Gamma(X)=r-\operatorname{rank}\mathcal R_X$. Hence $X$ is neat exactly when $\mathcal R_X=0$. For each place $v\mid p$ of $L$, normalize $v$ by $v(q)=1$, and set
\begin{equation}\label{eq:sloperow}
 s_v=\bigl(hv(\alpha_1),\ldots,hv(\alpha_r)\bigr)\in\{-1,0,1\}^r.
\end{equation}
Each row has exactly $a=h/e$ nonzero entries because the $h$ eigenvalues of negative slope counted with multiplicity correspond to $h/e$ distinct reciprocal pairs. Thus $a$ measures the number of distinct negative-slope roots.

\begin{lemma}[Valuation description]\label{lem:valuation}
The lattice $\mathcal R_X$ is the saturated integer kernel of the matrix with rows $s_v$, given by
\[
 \mathcal R_X=\{u\in\Z^r:s_v\cdot u=0\ \text{for every }v\mid p\}.
\]
It is invariant under the signed-permutation action of $G=\Gal(L/\Q)$ on the reciprocal pairs. This action is transitive on the set of pairs.
\end{lemma}
\begin{proof}
The monomial $\prod_i\alpha_i^{u_i}$ has complex absolute value one at all archimedean embeddings and valuation zero outside $p$. The displayed equations are precisely the assertion that its valuation also vanishes at every place above $p$. Kronecker's theorem therefore identifies these monomials with roots of unity. Conversely, roots of unity have zero valuation everywhere. The integer kernel of a rational matrix is saturated. The Galois action sends a root to a root, respects the inverse pairing, and permutes the places above $p$. The irreducibility in \eqref{eq:polynomial} gives transitivity.
\end{proof}

Stability implies that $\mathcal R_X$ contains no nonzero vector supported on a single coordinate and no $\e_i\pm\e_j$ for distinct indices $i,j$, where $\e_i$ denotes a standard basis vector. Indeed these relations would make a root torsion or identify distinct reciprocal pairs modulo torsion.

The valuation argument is the K3 analogue of the slope-space description of angle rank in \cite[Proposition 3.1]{DKZ}. The prime-degree argument below uses the cyclic representation in the proof of \cite[Corollary 3.6]{DKZ}. For the passage from a rank-one relation to an imaginary quadratic field and a relative norm, compare Lenstra and Zarhin \cite[Theorem 3.6 and Remark 3.6.1]{LZ} and Zarhin \cite[Theorems 1.1 and 2.15]{Zarhin2015} on abelian varieties. Here the unique positive and negative places give a converse in terms of the splitting of $p$.

\begin{lemma}[An odd-prime classification]\label{lem:prime}
Suppose $r$ is an odd prime. Up to replacing some representatives by their inverses, either $\mathcal R_X=0$ or
\begin{equation}\label{eq:normline}
 \mathcal R_X=\Z(1,\ldots,1).
\end{equation}
The nonzero case occurs if and only if $E$ contains an imaginary quadratic subfield $K$ in which $p$ is nonsplit. In that case $a$ is even and the primitive relation is a relative norm relation $\Nm_{E/K}(\alpha)=1$ after stabilization.
\end{lemma}
\begin{proof}
The permutation image of $G$ on the $r$ pairs is transitive, so its order is divisible by $r$. By Cauchy's theorem it contains an $r$-cycle. Choose a signed-permutation lift of that cycle in $G$. Multiplication by complex conjugation, which acts as $-1$ on the exponent lattice, changes the product of the signs along the cycle because $r$ is odd. Thus we may choose a lift whose sign product is $+1$. Reorienting the reciprocal pairs then makes this lift the ordinary cyclic permutation.

The rational permutation module of this cycle decomposes as the constant line and the augmentation space
\[
 \Q^r=\Q(1,\ldots,1)\oplus\left\{(x_i):\sum_i x_i=0\right\}.
\]
The augmentation space is irreducible over $\Q$ because the cyclotomic polynomial $\Phi_r$ is irreducible. The two summands are nonisomorphic. By Lemma~\ref{lem:valuation} the relation space $\mathcal R_X\otimes\Q$ is a submodule. It cannot contain the augmentation space, since that would contain $\e_i-\e_j$, and saturation would give a prohibited relation. Hence it is zero or the constant line. Saturation gives \eqref{eq:normline}. Orthogonality to any slope row implies that the numbers of its positive and negative entries agree, so $a$ is even in the nonzero case.

To identify the field, assume \eqref{eq:normline}. The signed action preserves the primitive line and hence its generator up to sign. The representatives and their inverses form two blocks of $r$ roots each, permuted by $G$. The setwise stabilizer of the first block is an index-two subgroup containing the stabilizer of a root in the first subset. Its fixed field is a quadratic subfield $K$ of $E$. Complex conjugation exchanges the two subsets, so $K$ is imaginary quadratic. The product of the roots in the first subset is the relative norm of its chosen root to $K$.

For the converse and the prime condition, let $K\subset E$ be any imaginary quadratic subfield and orient the roots by one embedding of $K$. Write $\gamma=\Nm_{E/K}(\alpha)$. Its valuations outside $p$ vanish and all its complex absolute values are one. Let $\mathfrak p_-$ and $\mathfrak p_+$ be the two exceptional places of $E$ described above. If $p$ splits in $K$, they restrict to distinct places of $K$, and the local valuation formula for the norm (a sum with positive local-degree weights) gives a nonzero valuation at both. If $p$ is nonsplit, the unique place of $K$ above $p$ is fixed by conjugation. As $\gamma\bar\gamma=1$, its valuation there is zero. Thus $\gamma$ is torsion exactly when $p$ is nonsplit, by Kronecker's theorem. In the stable situation the torsion relation is exact. It supplies the generator \eqref{eq:normline} in the second case. This proves the equivalence.
\end{proof}

\begin{corollary}[Rank-six classification]\label{cor:rank6}
If $\rho(X)=16$, either $\mathcal R_X=0$ or $e=1$, $r=3$, $h=2$, and $\mathcal R_X=\Z(1,1,1)$ after reorienting the reciprocal pairs. The nonzero case is equivalent to $E$ being sextic CM with an imaginary quadratic subfield in which $p$ is nonsplit.
\end{corollary}
\begin{proof}
By \eqref{eq:he} we have $er=3$ and $h\leq3$. For $r=1$ the relation lattice is zero because the root is not torsion. For $r=3$ we have $e=1$ and Lemma~\ref{lem:prime} applies. Its nonzero case has even $a=h$, hence $h=2$.
\end{proof}

\begin{remark}\label{rem:rank6}
Height two alone does not imply nonneatness in transcendental dimension six. The imaginary quadratic subfield and the nonsplitting condition are both necessary. There is at most one quadratic subfield of a degree-six number field, since two distinct quadratic subfields would generate a degree-four subfield. No imaginary quadratic action is assumed in the zero-relation case.
\end{remark}

\begin{remark}[The Frobenius torus]\label{rem:torus}
Over a stable finite extension, let $G_F$ be the Zariski closure over $\Q_\ell$ of the cyclic subgroup generated by $F$ in $\operatorname{GL}(V_\ell)$. Over a splitting field of $Q_X$, identify the diagonal torus acting by $t_i$ on $V_i^+$ and by $t_i^{-1}$ on $V_i^-$ with $\mathbb G_m^r$ (the eigenspaces are as in \eqref{eq:eigenspaces}). Its character $t\mapsto\prod_i t_i^{u_i}$ is trivial on $G_F$ exactly when $u\in\mathcal R_X$. Thus $G_F$ is a torus with character lattice $\Z^r/\mathcal R_X$, since $\mathcal R_X$ is saturated. For $\rho(X)=16$, its dimension is $1$ if $r=1$, $3$ if $r=3$ and $\mathcal R_X=0$, and $2$ in the exceptional case. In the last case, after reorientation, its split form inside $\mathbb G_m^3$ is $t_1t_2t_3=1$.
\end{remark}

\section{Invariant tensors and the cubic obstruction}\label{sec:tensors}
We use the stable field convention from Section~\ref{sec:arithmetic}. Fix $\ell\ne p$ and extend $\Q_\ell$ to a finite coefficient field $\Omega$ containing the roots of $Q_X$. Write
\begin{equation}\label{eq:eigenspaces}
 V_\ell\otimes\Omega=\bigoplus_{i=1}^r (V_i^+\oplus V_i^-),\qquad
 F|_{V_i^\pm}=\alpha_i^{\pm1}.
\end{equation}
Each summand has dimension $e$. The cup product pairs $V_i^+$ perfectly with $V_i^-$ and pairs it trivially with the other eigenspaces. Algebraicity of a subspace means that it is contained in the span of algebraic cycle classes over the coefficient field.

\begin{proposition}[Generation by relations]\label{prop:tensors}
If $\mathcal R_X=0$, then every invariant tensor is a linear combination of permutations of tensor products of degree-two invariant tensors. If $\mathcal R_X=\Z(1,\ldots,1)$, the invariants are generated by the degree-two and degree-$r$ invariants in the same manner. These assertions allow arbitrary Frobenius multiplicities $e$.
\end{proposition}
\begin{proof}
Choose bases of the summands of \eqref{eq:eigenspaces}. Semisimplicity implies that the invariant subspace in every tensor degree is spanned by pure eigentensors of eigenvalue one. In such a tensor, let $a_i^+$ and $a_i^-$ denote the numbers of slots of the two types belonging to the $i$th reciprocal pair. The condition of invariance says
\[
 (a_i^+-a_i^-)_{i=1}^r\in\mathcal R_X.
\]
For each $i$, permute the tensor factors to remove $\min(a_i^+,a_i^-)$ pairs of opposite types. Each removed pair is a degree-two invariant. If $\mathcal R_X=0$, this exhausts the tensor. If the lattice is the constant line, the remaining factors have the same number of occurrences of each representative, or the same number of occurrences of each inverse, with no opposite pairs left. They can be grouped into degree-$r$ invariant tensors. Vectors in a repeated eigenspace can be chosen independently in each slot. No one-dimensionality assumption is needed for this grouping. The equality of spans descends from $\Omega$ to $\Q_\ell$ by faithful scalar extension.
\end{proof}

The invariant space $I_2$ is algebraic by the square theorem \cite[Theorem 10.1]{IIK}. To apply this theorem to the transcendental summand, one can use an algebraic projector. Choose a rational zero-cycle $o$ of degree one, and a basis of geometric N\'eron--Severi classes $D_i$ defined over the stable finite field. If $G_{ij}=\deg(D_iD_j)$, the correspondence
\begin{equation}\label{eq:projector}
 \pi_{\tr}=\Delta_X-o\times X-X\times o-\sum_{i,j}(G^{-1})_{ij}D_i\times D_j
\end{equation}
acts as the projector onto $H^2_{\tr}$ on cohomology. The divisor intersection matrix is nonsingular. Rational coefficients allow $o$ to be obtained from any closed point. Formula \eqref{eq:projector} also defines an actual transcendental Chow projector (cf. \cite{KMP}). For the Tate argument we need only its realized action.

\begin{proposition}[Exceptional cubic tensors]\label{prop:cubic}
Assume the nonzero relation case of Corollary~\ref{cor:rank6}. Then
\begin{equation}\label{eq:cubic}
 \dim_{\Q_\ell} I_3=12,\qquad
 \dim_{\Q_\ell} D_\ell=2,\qquad
 D_\ell=(\textstyle\bigwedge^3 V_\ell)^{F=1}.
\end{equation}
Algebraicity of $D_\ell$, in the alternating transcendental K\"unneth component of $H^6_{\et}(X^3_{\bar k},\Q_\ell(3))$, implies algebraicity of all $I_n$.
\end{proposition}
\begin{proof}
In this case $e=1$. A cubic invariant cannot contain an inverse pair, since its remaining slot would have eigenvalue one. By the relation classification its factors are precisely one vector from each of $V_1^+,V_2^+,V_3^+$, or one from each of the three negative eigenspaces. The two triples have $3!$ orderings each, giving twelve distinct one-dimensional summands in the tensor product decomposition induced by \eqref{eq:eigenspaces}. Their alternating projections give two nonzero independent vectors in $\bigwedge^3 V_\ell$. This proves the dimensions.

For a root $\lambda$ of $Q_X$ the polynomial projector
\begin{equation}\label{eq:eigenproj}
 P_\lambda(F)=\prod_{\substack{\mu\text{ root of }Q_X\\\mu\ne\lambda}}
 \frac{F-\mu}{\lambda-\mu}
\end{equation}
acts on the transcendental realization by projecting to its $\lambda$-eigenspace. It is induced by a correspondence with coefficients in $\Omega$. Explicitly, with the convention that a correspondence acts by pushforward from the first factor to the second, the transpose of the graph of the $q$-power Frobenius morphism induces its pullback. In the corner cut out by $\pi_{\tr}$, the correspondence $q^{-1}\pi_{\tr}\circ{}^t\Gamma_{\mathrm{Fr}_q}\circ\pi_{\tr}$ induces $F$ on $V_\ell$. Polynomial constants are interpreted as multiples of $\pi_{\tr}$. We do not need the polynomial projectors to satisfy exact idempotent identities in Chow. Applying the three appropriate slot projections to either alternating tensor extracts a nonzero scalar multiple of the corresponding ordered eigentensor. Permuting the slots gives every ordering. Proposition~\ref{prop:tensors} and the algebraicity of $I_2$ finish the proof.
\end{proof}

\begin{corollary}[Reduction to the cube]\label{cor:cube}
For $\rho(X)=16$, the Tate conjecture on every self-power is equivalent to that on the cube $X^3$. In the nonexceptional cases the square already suffices.
\end{corollary}
\begin{proof}
Every odd cohomology group of a K3 surface vanishes, and the degree-zero and degree-four cohomology are Tate. The algebraic part of degree two is generated by divisors over a suitable finite extension. By the K\"unneth formula all remaining invariants of the cohomology of a self-power arise from the spaces $I_n$, with the appropriate Tate twists. Proposition~\ref{prop:tensors} and Proposition~\ref{prop:cubic} apply. All constructions use products, permutations and algebraic correspondences. Descent to any original finite field is by pushforward and division by the extension degree, as explained in Section~\ref{sec:arithmetic}.
\end{proof}

\section{Exterior Clifford transfer over finite fields}\label{sec:clifford}
\subsection{The standard Kuga--Satake correspondence}
Let $\mathcal X$ be a smooth proper lifting with projective generic fiber of a K3 surface $X$ over a mixed-characteristic discrete valuation ring, with fraction field $L_0$ a finite extension of a $p$-adic field. Assume the lifting preserves the rational geometric N\'eron--Severi space under specialization. After a finite extension we fix an ample class on the generic fiber and arrange that all the geometric divisor classes used below are represented by divisors over the relevant fields. Choose an embedding of $L_0$ into $\C$ and write $S$ for the resulting complex K3 surface. Let
\[
 T=\NS(S)_{\Q}^{\perp}\subset H^2(S,\Q),\qquad
 P=H^2(S,\Q)_{\prim},
\]
where the primitive space is the orthogonal complement of an ample rational divisor class. Denote the cup-product bilinear form on $P$ by $B$. We write $D=\dim_{\Q}P=21$. The Clifford algebra $\Cl(P)$ has defining relation $v^2=B(v,v)1$. Its even part $C=\Cl^+(P)$ has dimension $2^{D-1}$.

The standard Kuga--Satake construction endows the full even Clifford algebra with a polarizable weight-one Hodge structure. Let $A$ be an abelian variety realizing it, so that $H^1(A,\Q)=C$ with this Hodge structure. For a nonisotropic rational vector $w\in P$, the specified standard embedding is
\begin{equation}\label{eq:j}
 j_w:P(1)\longrightarrow\End(C),\qquad j_w(v)(a)=vaw.
\end{equation}
The choice of $w$ requires no Hodge condition. The Hodge action on the Clifford model comes from left spin multiplication. Conjugation by that action yields the Hodge equivariance of \eqref{eq:j}. See \cite[Sections 3.1--3.3]{Floccari} for this convention. Algebraicity of the standard correspondence means that an algebraic cycle induces this map after identifying $\End(H^1(A))$ with the appropriate normalized K\"unneth component of $H^2(A^2)$. The full primitive model is allowed by \cite[Remark 3.4]{Floccari}, even when the transcendental model is used to prove algebraicity. A change from $w$ to another nonisotropic $w'$ replaces $j_w(v)$ by the composite of $j_w(v)$ with right multiplication by $w^{-1}w'$. This is an invertible even Clifford element. Right multiplication by it is a weight-one Hodge endomorphism and hence algebraic. A change of polarization likewise amounts to an algebraic rational isogeny on the identified dual factor.

\begin{theorem}[Exterior transfer]\label{thm:exterior}
Let $X/k$ be a K3 surface admitting a rank-preserving projective characteristic-zero lift as above. Suppose its standard Kuga--Satake correspondence \eqref{eq:j} is algebraic. Then for every $\ell\ne p$ and every $0\leq n\leq 22-\rho(X)$,
\[
 (\textstyle\bigwedge^n V_\ell)^{F=1}
\]
is represented by algebraic cycles with $\Q_\ell$-coefficients on $X^n$, in the alternating transcendental K\"unneth component. The assertion holds over $k$ and every finite extension of $k$.
\end{theorem}

We divide the proof into its algebraic and specialization steps. The inverse identities below hold on cohomological realizations. Section~\ref{subsec:residual} discusses the additional issue of splitting in Chow motives.

\subsection{The alternating multiplication map and its trace pairing}
Following the exterior construction in \cite[Proposition 2.1]{CliffordNote}, for $1\leq n\leq\dim T$ define the map
\begin{align}\label{eq:Jn}
 J_n:\bigwedge^n T(1)&\longrightarrow\End(C),\nonumber\\
 v_1\wedge\cdots\wedge v_n&\longmapsto
 \frac1{n!}\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
 j_w(v_{\sigma(1)})\cdots j_w(v_{\sigma(n)}).
\end{align}
In this notation $\bigwedge^n T(1)$ means $\bigwedge^n(T(1))=(\bigwedge^nT)(n)$. The map is algebraically induced on the alternating transcendental K\"unneth component of $S^n$. Indeed, the maps $j_w$ are induced by the given Kuga--Satake cycle, and products in the endomorphism representation are contractions using evaluation on the dual of $H^1(A)$. These contractions are algebraic because the degree-one projectors of abelian varieties are algebraic \cite{DM}, and the duality, including the Lefschetz isomorphism used to identify the dual with a twist of $H^1(A)$, is algebraic \cite{Kunnemann}. The surface projector and permutations of the surface factors are algebraic. This yields \eqref{eq:Jn} by tensoring, composing and alternating the specified correspondences.

For $\eta=v_1\wedge\cdots\wedge v_n$, put
\[
 c_n(\eta)=\frac1{n!}\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)
 v_{\sigma(1)}\cdots v_{\sigma(n)}\in\Cl(P).
\]
Since left and right Clifford multiplications commute, we have
\begin{equation}\label{eq:Jexplicit}
 J_n(\eta)(a)=c_n(\eta)aw^n,\qquad a\in C.
\end{equation}
The parity of $c_n(\eta)$ and of $w^n$ is the same, so the product lies in $C$. Evaluating at $a=1$, the Poincar\'e--Birkhoff--Witt basis of the Clifford algebra and invertibility of $w$ imply injectivity. For the inverse on the image, we use a direct trace calculation.

Let $B_n$ be the determinant pairing on $\bigwedge^n T$ defined by
\[
 B_n(v_1\wedge\cdots\wedge v_n,u_1\wedge\cdots\wedge u_n)
 =\det(B(v_i,u_j))_{1\leq i,j\leq n}.
\]
After normalizing the weights this is a nondegenerate rational pairing. The trace pairing on $\End(C)$ is $(x,y)\mapsto\Tr(xy)$, where $\Tr$ denotes ordinary linear trace.

\begin{lemma}[Clifford trace identity]\label{lem:trace}
For every $\eta,\xi\in\bigwedge^n T$,
\begin{equation}\label{eq:trace}
 \Tr\bigl(J_n(\eta)J_n(\xi)\bigr)
 =2^{D-1}(-1)^{n(n-1)/2}B(w,w)^n B_n(\eta,\xi).
\end{equation}
Consequently $J_n$ admits an algebraically induced left inverse on realizations.
\end{lemma}
\begin{proof}
Choose an orthogonal basis $v_1,\ldots,v_D$ of $P$ whose first $\dim T$ vectors form an orthogonal basis of $T$. For increasing index sets $I,J$ of cardinality $n$ in this first block, let $v_I,v_J$ denote their Clifford monomials and $\eta_I,\eta_J$ the corresponding exterior basis vectors. Anticommutation for distinct orthogonal basis vectors gives $c_n(\eta_I)=v_I$. By \eqref{eq:Jexplicit}, the composite $J_n(\eta_I)J_n(\eta_J)$ is left multiplication by $v_Iv_J$ followed by right multiplication by $w^{2n}=B(w,w)^n$. The latter is a scalar.

If $I\ne J$, the product $v_Iv_J$ is a nonzero scalar multiple of the monomial indexed by the nonempty even set $I\mathbin{\triangle}J$. Left multiplication by this monomial takes the even Clifford basis indexed by subsets $K$ of even cardinality to scalar multiples of the basis vectors indexed by $(I\mathbin{\triangle}J)\mathbin{\triangle}K$. This permutation has no fixed basis position, so its trace is zero. If $I=J$, then
\[
 v_I^2=(-1)^{n(n-1)/2}\prod_{i\in I} B(v_i,v_i).
\]
The trace of the identity on $C$ is $2^{D-1}$. Since the exterior pairing is diagonal in the basis $\eta_I$, this proves \eqref{eq:trace} by bilinearity.

Let $c_n^*=2^{D-1}(-1)^{n(n-1)/2}B(w,w)^n\ne0$. In the application $D=21$ and $n=3$, so $c_3^*=-2^{20}B(w,w)^3$. The two pairings are induced by algebraic duality. For the first, the alternating projector is self-adjoint and the determinant pairing is $n!$ times the restriction of the tensor cup-product pairing under the averaged antisymmetrization convention. The second is induced by composition and evaluation on the weight-one abelian motive. The sign of its categorical trace is adjusted to give ordinary linear trace on $H^1$. These dualities and their inverses are algebraic, using the surface projector and the abelian Lefschetz operators. Hence the adjoint $J_n^\dagger$ is algebraically induced and \eqref{eq:trace} reads $J_n^\dagger J_n=c_n^*\Id$ on realizations. The map $R_n=(c_n^*)^{-1}J_n^\dagger$ is the required left inverse. More explicitly, write $Z=A^2$, $N=\dim Z$ and let $W_n\subset H^{2n}(S^n,\Q)(n)$ be the alternating transcendental summand. With the source and target projectors inserted, the two maps are induced by cycles
\begin{equation}\label{eq:cycles}
 \Gamma_n\in\CH^{n+1}(S^n\times Z)_{\Q},\qquad
 \Psi_n\in\CH^{N+n-1}(Z\times S^n)_{\Q}.
\end{equation}
The forward correspondence has cohomological degree $2(1-n)$ and the return correspondence degree $2(n-1)$. With the Tate twists, both have weight zero. They satisfy
\[
 (\Gamma_n)_*|_{W_n}=J_n,\qquad (\Psi_n)_*J_n=\Id_{W_n}.
\]
These are realized identities. The composition need not equal the alternating Chow projector modulo rational equivalence.
\end{proof}

\begin{remark}
The trace calculation uses the actual standard map \eqref{eq:j}. It cannot be deduced merely from the existence of an injective Hodge map $T(1)\to\End(H^1(A))$. In particular the argument does not identify an arbitrary cohomological splitting with a Chow splitting. The odd dimension $D=21$ will also be useful in the good-reduction argument, independent of the parity of $\dim T$.
\end{remark}

\subsection{Potential good reduction and specialization}
We first descend the entire finite collection of data simultaneously, preserving the realized identities. Extend the embedding $L_0\hookrightarrow\C$ to an algebraic closure $L_0^{\mathrm{alg}}$. After a finite extension of $L_0$, the polarization of the lifted K3 surface and its geometric divisor classes can be taken over $L_0$. Choose a degree-one rational zero-cycle on the generic fiber, and use it and a basis of the geometric N\'eron--Severi space to form \eqref{eq:projector} there. Keep this lifted surface, the polarization, and the chosen surface projectors constant. Spread $A$, a polarization on $A$, the right multiplications by a rational basis of $C$, the cycle inducing $j_w$, and the cycles in \eqref{eq:cycles} over a finitely generated integral $L_0^{\mathrm{alg}}$-algebra inside $\C$. The right multiplications are rational Hodge endomorphisms of a weight-one structure and hence are induced by abelian endomorphisms up to isogeny. Clearing denominators before spreading them makes them honest morphisms. Shrink the base so that it is smooth and geometrically connected, the abelian variety spreads to an abelian scheme, and all cycles and morphisms are defined on the families. The complex point inducing the original data lies on this open base.

Choose a closed $L_0^{\mathrm{alg}}$-point of the base. Its complex point and the original point can be joined by a path in the connected complex manifold obtained from the base. The Betti cohomologies of the smooth proper families form local systems, and the actions of the relative algebraic cycles are morphisms of these local systems. Thus parallel transport preserves their realized composites, as well as all the right Clifford actions, the pairing, and the formula for $j_w$ in the regular Clifford module. The primitive cohomology of the constant K3 surface is unchanged. In particular \eqref{eq:Jexplicit}, \eqref{eq:trace}, and the two identities following \eqref{eq:cycles} hold at the chosen point after transport of the rational identifications. The fiber at the closed point need not be the original complex abelian variety. All of its required equations, cycles and morphisms involve only finitely many elements of $L_0^{\mathrm{alg}}$ and hence are defined over one finite extension of $L_0$. Betti--\'etale comparison gives the transported identities for every $\ell$.

\begin{lemma}[Good reduction of the Clifford realization]\label{lem:good}
For the descended realization just chosen, the abelian variety acquires good reduction after a further finite extension. All the realized identities in Lemma~\ref{lem:trace} specialize to the special fibers.
\end{lemma}
\begin{proof}
Enlarge the local field so that the polarization, all right Clifford actions, and the cycle inducing $j_w$ are defined. Denote its inertia group by $\mathcal I$. For any $\ell\ne p$, the primitive $\ell$-adic cohomology with its normalization is unramified by smooth proper base change. The $\ell$-adic cyclotomic character is also unramified. In the even Clifford realization of $H^1(A)$, an inertia operator commutes with the right regular action of $C\otimes\Q_\ell$. Every such operator is left multiplication by some invertible element $x$ of that algebra (evaluate a right-module endomorphism at the identity). Since $j_w$ is algebraically induced and its source is unramified, the same inertia operator commutes with $j_w(v)$ for every primitive vector $v$.

We use the regular-module centralizer argument of \cite[proof of Proposition 3.6]{Floccari} in this inertia setting. For $u,v\in P$ the product $j_w(u)j_w(v)$ is $B(w,w)$ times left multiplication by $uv$. The products $uv$ generate the even Clifford algebra. Thus $x$ commutes with the entire even algebra. In odd dimension the even Clifford algebra of a nondegenerate quadratic space is central simple, so $x$ is a scalar in $\Q_\ell^\times$. The polarization on $H^1(A)$ is preserved by inertia, since the cyclotomic character is unramified. It follows that this scalar is $1$ or $-1$. The inertia image is finite, so after a further finite extension it is trivial. The argument is over $\Q_\ell$, with $\ell\ne p$, and applies also when $p=2$ because the two signs are distinct in the characteristic-zero coefficient field and no integrality or prime-to-$p$ level assumption is used. More explicitly, one can pass to a finite extension corresponding to an open Galois subgroup whose intersection with the inertia group lies in the kernel of this finite inertia character. The N\'eron--Ogg--Shafarevich criterion \cite[Theorem 1]{SerreTate} gives good reduction. It suffices to make this extension for one $\ell$, since good reduction of the abelian variety then implies unramifiedness for all $\ell\ne p$.

The abelian endomorphisms and polarizations extend to the good models. The degree-one rational zero-cycle on the generic K3 fiber specializes to a degree-one rational zero-cycle. By rank preservation, the specialized divisors in the chosen basis span the entire geometric N\'eron--Severi space over $\Q$. Their intersection matrix is unchanged by specialization. Thus the specialization of the generic projector \eqref{eq:projector} is the same formula for the special fiber, using those specialized data. On realization it cuts out precisely $V_\ell$ after twisting. Permutation graphs also specialize, so the averaged alternating projector composed with the tensor powers of this projector cuts out $\bigwedge^n V_\ell$.

Specialize $\Gamma_n$ and $\Psi_n$ on the smooth proper models by the Chow specialization map (closure followed by restriction to the special fiber). Specialization is compatible with products, pullback and pushforward as used in composition. Cycle classes and their actions are compatible with smooth proper base change \cite[Section 20.3]{Fulton}. Put $J_{n,\eta},R_{n,\eta}$ for the realized maps on the geometric generic fiber and $J_{n,0},R_{n,0}$ for their specializations. All these maps are understood with the indicated projectors and Tate twists. Under the smooth proper comparison isomorphisms the two identities are
\[
 R_{n,\eta}J_{n,\eta}=\Id_{\bigwedge^n(T_\ell(1))},
 \qquad R_{n,0}J_{n,0}=\Id_{\bigwedge^n V_\ell},
\]
where $T_\ell$ is the untwisted transcendental $\ell$-adic realization of the geometric generic fiber. In particular the second identity holds for every $\ell\ne p$ over the same finite residue-field extension. No Chow-level inverse identity is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exterior}]
Let $k'/k$ be the finite residue-field extension obtained in Lemma~\ref{lem:good}, and let $A_0$ denote the abelian reduction. Enlarge $k'$ if necessary so that all the geometric divisors used in the transcendental projector are defined. For a class $z\in(\bigwedge^n V_\ell)^{F=1}$ (or a class fixed by the Frobenius of a prescribed finite extension), the specialized map $J_{n,0}$ sends $z$ to an invariant in
\[
 \End_{\Q_\ell}(H^1_{\et}(A_{0,\bar k},\Q_\ell)).
\]
The invariant condition means precisely that this endomorphism commutes with the relevant Frobenius. Tate's isogeny theorem \cite{Tate} identifies this centralizer with the endomorphisms of $A_0$ over that finite field, tensored with $\Q_\ell$ (with the usual opposite-ring convention for $H^1$). It is therefore represented by algebraic correspondences, or equivalently by the appropriate divisor tensors under the polarization identification. Apply the specialized return correspondence inducing $R_{n,0}$ to these divisor cycles on $A_0^2$. Its realized composite with $J_{n,0}$ is the identity, so the resulting codimension-$n$ class on $X^n$ is $z$. The case $n=0$ is immediate.

For a finite extension not containing $k'$, carry out the construction over its compositum with $k'$, then take the trace of the algebraic cycle and divide by the degree. This proves the assertion over every finite extension and at every auxiliary prime. Only the weight-one Tate theorem is used in the final algebraicity step.
\end{proof}

\section{The exceptional quadratic form and the main theorems}\label{sec:mainproof}
\subsection{A lift carrying the Frobenius field}
Suppose $X$ is nonneat with $\rho(X)=16$ and take $k$ stable. We need a projective lift over a finite extension of $W(k)[1/p]$ on which the action of the sextic field $E$ lifts and specialization preserves the rational geometric Picard group. We use the CM lifting theorem of Ito, Ito and Koshikawa in the form \cite[Theorem 3.10]{IIK25}. This form of the lifting theorem specifies the endomorphism field and applies in characteristics two and three as well. See also \cite[Theorem 9.7 and Corollary 9.11]{IIK} for the construction and its relation to quasi-canonical lifts.

Write $t(X)$ for the numerical transcendental motive with twist $(1)$ in the notation of \cite[Section 2]{IIK25}. Let $\phi$ be the endomorphism given by $q^{-1}$ times the transposed Frobenius graph in the corner cut out by $\pi_{\tr}$. Its realization is $F$ on $V_\ell$. The square theorem and semisimplicity identify numerical and $\ell$-adic homological equivalence on the square \cite[Corollary 2.2]{IIK25}. In particular we can read identities of these endomorphisms on $V_\ell$. By \cite[Theorem 2.8 and Corollary 2.9]{IIK25},
\[
 Z(\End(t(X)))=\Q[\phi]\simeq E,\qquad
 \dim_E\End(t(X))=e^2=1.
\]
Here $e=1$ by Corollary~\ref{cor:rank6}. Thus $E$ itself is a maximal subfield. Transposition sends $\phi$ to $\phi^{-1}$ because $F$ preserves the cup product on $V_\ell$. Its restriction to $E$ is complex conjugation.

The hypotheses of \cite[Theorem 3.10]{IIK25} are now satisfied. We obtain a projective lift $\mathcal X$ over the ring of integers of a finite extension of $W(k)[1/p]$, with the asserted Picard isomorphism. The endomorphisms of its relative homological transcendental motive specialize isomorphically onto $E$ inside the numerical endomorphisms of the special fiber over the enlarged residue field. Restriction to the generic fiber identifies the relative and generic homological endomorphism algebras \cite[Remark 3.2]{IIK25}. On the special fiber the element $\phi$ here is the base change of the original correspondence. The normalized Frobenius for a residue extension of degree $j$ is $\phi^j$ and generates the same field by stability.

Choose a complex embedding and let $S$ and $T$ be as in Section~\ref{sec:clifford}. The lifted correspondences give an action of $E$ by Hodge endomorphisms on $T$. By comparison and smooth proper base change the endomorphism $F_H$ corresponding to $\phi$ acts as $F$ on the specialized normalized realization. Hence $F_H$ is an isometry of the actual rational cup-product form $B$, and the adjoint on $E$ is complex conjugation. In particular, $K=\Q(\sqrt{-d})$ acts with conjugate adjoint for a positive squarefree integer $d$, and $\dim_K T=3$.

\begin{remark}[Hodge types of the invariant lines]\label{rem:types}
Let $\tau:K\hookrightarrow\C$ be the embedding through which $K$ acts on $H^{2,0}(S)$. In the decomposition $T_\C=T_\tau\oplus T_{\bar\tau}$, the space $T_\tau$ has one dimension of type $(2,0)$ and two of type $(1,1)$. Indeed $H^{0,2}(S)$ belongs to $T_{\bar\tau}$ by complex conjugation. The eigenvalues of $F_H$ on $T_\tau$ are the three images of $\alpha$ under the embeddings of $E$ extending $\tau$, and their product is one. Proposition~\ref{prop:cubic} therefore gives
\[
 \ker(\textstyle\bigwedge^3 F_H-1)_{\C}
 =\bigwedge^3T_\tau\oplus\bigwedge^3T_{\bar\tau}.
\]
The two summands have respective Hodge types $(4,2)$ and $(2,4)$, or $(1,-1)$ and $(-1,1)$ after twisting by $(3)$. The rational kernel corresponds to $D_\ell$ under comparison after the twist. Its intersection with the Hodge classes is zero. This calculation concerns the chosen lift.
\end{remark}

\subsection{The quadratic form of the lift}

\begin{lemma}[The rational form]\label{lem:hermitian}
Let $(T,B)$ be a six-dimensional polarized rational Hodge structure of K3 type, of signature $(2,4)$. Write $U$ for the rational hyperbolic plane. Suppose an imaginary quadratic field $K=\Q(\sqrt{-d})$ acts on $T$ with adjoint complex conjugation. Then, for some $c\in\Q_{>0}$,
\begin{equation}\label{eq:form}
 (T,B)\simeq U^{\oplus2}\perp\langle-c,-cd\rangle.
\end{equation}
Consequently there is an isometric embedding
\begin{equation}\label{eq:embedding}
 (T,B)\hookrightarrow U^{\oplus3}\perp\langle-b\rangle
\end{equation}
for a positive integer $b$. Both assertions are isometric statements for the given cup-product form.
\end{lemma}
\begin{proof}
Let $J$ be multiplication by $\sqrt{-d}$. Then $J^2=-d$ and $J$ is skew-adjoint. The $K$-Hermitian form whose trace is $B$ can explicitly be written (linear in its first argument)
\[
 H(x,y)=\frac12\left(B(x,y)-\frac{B(Jx,y)}d\sqrt{-d}\right).
\]
It has signature $(1,2)$ at the chosen complex embedding. Meyer's theorem gives a nonzero rational isotropic vector for $B$ because the form is indefinite of dimension six. As $H(x,x)=B(x,x)/2$, this vector is Hermitian isotropic. To split a Hermitian hyperbolic plane over $K$, choose an isotropic vector $x$, a vector pairing nontrivially with $x$, normalize the pairing to one and subtract a suitable multiple of $x$ to make the second vector isotropic. Its rational trace form is a four-dimensional hyperbolic space since the $K$-line generated by $x$ is a totally isotropic rational plane, so the Witt index is two. The orthogonal Hermitian complement is a negative line. Its trace form is $\langle-c,-cd\rangle$ for a positive rational $c$ after writing a $K$-basis as $1,\sqrt{-d}$. This proves \eqref{eq:form}.

Adjoin a positive line $\langle c\rangle$ to \eqref{eq:form}. The two opposite coefficients $c,-c$ form a hyperbolic plane over $\Q$, giving $U^{\oplus3}\perp\langle-cd\rangle$. Choose a positive integer $b$ in the square class of $cd$. A rational rescaling of a basis of the last line identifies the result with the target in \eqref{eq:embedding}. The inclusion of the original form is isometric, as required.
\end{proof}

\subsection{Algebraicity of the exceptional classes}
By Lemma~\ref{lem:hermitian} the lift constructed above satisfies the isometric embedding required by Floccari \cite[Theorem 5.11(i)]{Floccari}. His conclusion is algebraicity of the standard Kuga--Satake correspondence. The formulation in \cite[Section 3.3 and Remark 3.4]{Floccari} includes the full primitive model of \eqref{eq:j}. In particular we have exactly the map used in the trace and good reduction arguments.

\begin{proof}[Proof of Theorem~\ref{thm:generators} and the $\ell$-adic assertion of Theorem~\ref{thm:main}]
Work first over a stable field. Corollary~\ref{cor:rank6} gives the claimed characterization of nonneatness. In the neat case Proposition~\ref{prop:tensors} gives the generators, and algebraicity follows from the square theorem, as in \cite[Proposition 5.3]{IIK25}.

In the nonneat case apply Theorem~\ref{thm:exterior} with $n=3$ to the lift just constructed. This proves algebraicity of $D_\ell$. Proposition~\ref{prop:cubic} gives the dimensions and recovers the ordered cubic tensors. In particular the span of the images of $D_\ell$ under the slotwise Frobenius correspondences and permutations equals $I_3$, since equality holds after extending scalars to $\Omega$. Proposition~\ref{prop:tensors} gives algebraicity in every degree. The K\"unneth and trace arguments of Corollary~\ref{cor:cube} finish the proof over every finite extension. The crystalline assertion follows in Corollary~\ref{cor:crystalline}.
\end{proof}

\begin{corollary}\label{cor:high}
If $X$ is a K3 surface over a finite field with $\rho(X)\geq16$, then $\Tate(X^m)$ holds for every $m\geq1$.
\end{corollary}
\begin{proof}
The case $\rho(X)=16$ was proved above. The geometric Picard number over a finite field is even by \eqref{eq:he} in finite height and is twenty-two in the supersingular case. For $\rho(X)\geq18$ the assertion is \cite[Propositions 5.3 and 5.7]{IIK25}.
\end{proof}

\subsection{The crystalline realization}\label{subsec:crystalline}
The $\ell$-adic result also supplies enough rational cycles for the crystalline version, by the comparison argument of \cite[Lemma 10.4]{IIK}. We give the argument for all powers and codimensions, without assuming semisimplicity in crystalline cohomology.

\begin{corollary}[Crystalline Tate conjecture]\label{cor:crystalline}
Let $X$ be a K3 surface over a finite field $k$ of characteristic $p$, with geometric Picard number at least $16$. For every $m\geq1$, every finite extension $k'/k$ and every $0\leq c\leq 2m$, put $Y=(X_{k'})^m$. The crystalline cycle-class map
\[
 \cl_{\mathrm{cris}}:\CH^c(Y)_\Q\otimes_\Q\Q_p
 \longrightarrow
 \bigl(H^{2c}_{\mathrm{cris}}(Y/W(k'))[1/p]\bigr)^{\varphi=p^c}
\]
is surjective. Here $\varphi$ is the absolute, Witt-Frobenius-semilinear crystalline Frobenius.
\end{corollary}
\begin{proof}
Write $k'=\F_{p^a}$, $q'=p^a$, $K_0=W(k')[1/p]$, and $d_Y=2m$. Fix $\ell\ne p$. On the $\ell$-adic cohomology of $Y$ Frobenius is semisimple by the K3 semisimplicity theorem and K\"unneth. Let $s$ be the dimension of $H^{2c}_{\et}(Y_{\overline{k'}},\Q_\ell(c))^{F=1}$, where $F$ now denotes the Frobenius of $k'$. Poincar\'e duality and semisimplicity give a perfect pairing with the invariant subspace in complementary degree and twist. By Corollary~\ref{cor:high}, choose rational cycles $z_1,\ldots,z_s$ in codimension $c$ and $w_1,\ldots,w_s$ in codimension $d_Y-c$ over $k'$ whose classes are bases of these spaces. Their rational intersection matrix $(\deg(z_i\cdot w_j))$ is invertible. The crystalline classes of the $z_i$ lie in the $\varphi=p^c$ space and are linearly independent over $\Q_p$ by the same intersection matrix (compatibility of cycle classes with products and degrees).

Put $H=H^{2c}_{\mathrm{cris}}(Y/W(k'))[1/p]$ and $U_c=\ker(\varphi^a-(q')^c\Id\mid H)$. The characteristic polynomial of $\varphi^a$ on $H$ agrees with that of the unnormalized $q'$-Frobenius on $H^{2c}_{\et}(Y_{\overline{k'}},\Q_\ell)$ by Katz--Messing \cite[Theorem 1]{KatzMessing}. The algebraic multiplicity of $(q')^c$ is $s$ by $\ell$-adic semisimplicity, so $\dim_{K_0}U_c\leq s$. On $U_c$, the semilinear map $p^{-c}\varphi$ has $a$th power the identity and defines a semilinear action of $\Gal(K_0/\Q_p)$. Galois descent for vector spaces gives
\[
 \dim_{\Q_p}H^{\varphi=p^c}=\dim_{K_0}U_c\leq s.
\]
The $s$ independent cycle classes already found attain this upper bound, so they span the crystalline Tate space. The argument is over the prescribed field $k'$ and uses only rational crystalline cohomology.
\end{proof}

\Needspace{12\baselineskip}
\section{Which sextic fields occur?}\label{sec:example}
\subsection{A criterion for a prescribed field and characteristic}
Call a sextic CM field $E$ an \emph{exceptional root field in characteristic $p$} if it is isomorphic to the stable normalized transcendental Frobenius field of some nonneat K3 surface of geometric Picard number sixteen over a finite field of characteristic $p$. The degree of the finite field over $\F_p$ is allowed to vary. Write $E^+$ for the maximal totally real subfield.

Zarhin \cite[Section 7]{Zarhin2015} used the local decomposition below to construct nonneat abelian threefolds, taking $p$ inert in the imaginary quadratic field. Ito, Ito and Koshikawa \cite[Example 5.10]{IIK25} combined that construction with Ito's realization theorem to obtain nonneat K3 surfaces for every $p\geq5$. Here we prescribe both $E$ and $p$. The two nonzero slopes force the local condition, which also handles ramification in $K$. For related constructions of Weil numbers by principalizing ideals, see \cite[proof of Lemma 6.2]{Ito} and \cite[Algorithm 6.2 and Theorem 6.4]{AFV}. The local degree governing the height also appears in the good reduction theorem for CM K3 surfaces \cite[Theorem 1.1]{ItoCM}.

\begin{theorem}[Local criterion for exceptional root fields]\label{thm:local}
Let $E$ be a sextic CM field and $p$ a prime. Consider the following conditions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item\label{it:geometric} $E$ is an exceptional root field in characteristic $p$.
\item\label{it:local} There is an imaginary quadratic subfield $K\subset E$ such that $K_p=K\otimes_{\Q}\Q_p$ is a field and
\begin{equation}\label{eq:local}
 E^+\otimes_{\Q}\Q_p\simeq\Q_p\times K_p
\end{equation}
as $\Q_p$-algebras.
\end{enumerate}
Condition \ref{it:geometric} implies \ref{it:local} for every $p$. For $p\geq5$ the two conditions are equivalent. For every $p$, condition \ref{it:local} yields a polynomial satisfying \cite[Condition 1.1]{Ito} with $m=3$, $e=1$, $h=2$ whose roots generate $E$ even after passage to any positive power.
\end{theorem}
\begin{proof}
\emph{Necessity.}
By Corollary~\ref{cor:rank6}, there is an imaginary quadratic $K\subset E$ in which $p$ is nonsplit, and $e=1$, $h=2$. In particular $E=E^+K$. The unique places $\mathfrak p_-$ and $\mathfrak p_+$ of negative and positive slope each have local degree two, by irreducibility of the negative-slope factor and complex conjugation. Both completions contain $K_p$, so both equal $K_p$ up to $\Q_p$-isomorphism. The two places lie over one place $\mathfrak q$ of $E^+$, which splits in $E/E^+$. Hence $E^+_{\mathfrak q}\simeq K_p$. Since $[E^+:\Q]=3$, the remaining local factor is $\Q_p$.

\emph{Construction of the spectrum.}
Conversely, tensoring \eqref{eq:local} with $K_p$ gives
\begin{equation}\label{eq:threeplaces}
 E\otimes_{\Q}\Q_p\simeq K_p\times(K_p\otimes_{\Q_p}K_p)
 \simeq K_p\times K_p\times K_p.
\end{equation}
Conjugation fixes the first place and exchanges the other two, denoted by $\mathfrak p$ and $\overline{\mathfrak p}$. Let $\delta\in\{1,2\}$ be the ramification index of $K_p/\Q_p$. By finiteness of the class group choose $a\geq1$ and $\beta\in E^\times$ with $(\beta)=\mathfrak p^a$. Set
\[
 \alpha=\beta/\bar\beta,\qquad q=p^{2a/\delta}.
\]
The exponent is an integer. At each of the three places the discrete valuation of $p$ is $\delta$, so the discrete valuation of $q$ is $2a$. The respective slopes of $\alpha$, with $v(q)=1$, are $0,1/2,-1/2$. Each occurs twice among the embeddings into $\overline{\Q}_p$. This calculation includes $\delta=2$. Also, $\alpha$ is a unit away from $p$, every complex conjugate has absolute value one, and $\alpha$ is nontorsion.

For $j\geq1$ put $M=\Q(\alpha^j)$. Every embedding of $M$ into $\overline{\Q}_p$ has $[E:M]$ extensions to $E$, so the multiplicity two of each valuation implies $[E:M]\mid2$. Conjugation acts on $M$ by sending $\alpha^j$ to $\alpha^{-j}\ne\alpha^j$, so $[M:\Q]$ is even. These two conditions force $M=E$.

Thus $L(t)=\prod_{\sigma:E\hookrightarrow\overline{\Q}}(1-\sigma(\alpha)t)$ is rational, irreducible of degree six and integral away from $p$. The two negative-slope embeddings correspond to one place of local degree two and hence to one irreducible factor over $\Q_p$. This verifies all of \cite[Condition 1.1]{Ito}. The relative norm of $\alpha$ to $K$ is torsion by the nonsplitting argument in Lemma~\ref{lem:prime}.

\emph{Geometric realization.}
For $p\geq5$ apply \cite[Theorem 1.3 and Remark 1.4]{Ito}. The case $p=5$ is included since $m=3<10$. For some $N\geq1$ there is a K3 surface over $\F_{q^N}$ with normalized transcendental eigenvalues $\sigma(\alpha)^N$, height two and geometric Picard number sixteen. Since $\Q(\alpha^j)=E$ for all $j\geq1$, its stable root field is $E$. Corollary~\ref{cor:rank6} proves nonneatness.
\end{proof}

The restriction $p\geq5$ in the converse enters only through geometric realization. Theorem~\ref{thm:main} has no such restriction. Sections~\ref{subsec:three} and~\ref{subsec:two} give explicit realizations for particular fields in characteristics three and two, respectively.

\begin{corollary}[Density for a fixed field]\label{cor:density}
For a sextic CM field $E$, let $\mathcal P(E)$ be the set of rational primes at which $E$ occurs as an exceptional root field. If $E$ has no imaginary quadratic subfield or if $E^+/\Q$ is Galois, then $\mathcal P(E)$ is empty. In every other case $\mathcal P(E)$ has natural density $1/4$ among the rational primes.
\end{corollary}
\begin{proof}
Necessity in Theorem~\ref{thm:local} excludes the first case and also excludes a Galois cubic field, whose completions above a fixed prime all have the same degree. Otherwise write $E=E^+K$ as above. The normal closure $L$ of $E^+$ is totally real with Galois group $S_3$, so $L\cap K=\Q$ and $\Gal(LK/\Q)\simeq S_3\times C_2$. Outside $2,3$ and the ramified primes of $LK$, condition~\ref{it:local} requires a transposition in $S_3$ and the nonidentity element of $C_2$. Indeed, the degree-two factor and $K_p$ are then both the unramified quadratic extension of $\Q_p$. The Chebotarev density theorem gives $3/12=1/4$.
\end{proof}

\begin{corollary}[Uniqueness after finite extension]\label{cor:spectral}
Let $X_1,X_2$ be nonneat K3 surfaces of geometric Picard number sixteen in the same characteristic. Their stable root fields are isomorphic if and only if their normalized transcendental Frobenius polynomials agree over some common finite extension of their fields of definition.
\end{corollary}
\begin{proof}
Equality of the polynomials persists under further extension and implies isomorphism of the stable root fields. Conversely, first pass to a common stable field and identify the two root fields with $E$. Choose a root $\alpha_i$ of each polynomial in $E$. By \eqref{eq:threeplaces} there is only one pair of conjugate places above $p$ exchanged by complex conjugation. The nonzero slopes occur there. Replacing $\alpha_2$ by its inverse if necessary, the valuations of $\alpha_1,\alpha_2$ agree at every finite place. Their quotient is torsion by Kronecker's theorem. Raising both roots to the order of this quotient gives the same root, which still generates $E$ by stability. Its six conjugates give both polynomials over the resulting field.
\end{proof}

\subsection{Inert and ramified examples}

\begin{example}[An explicit polynomial in characteristic seven]\label{ex:seven}
Let $K=\Q(i)$, $f(x)=x^3-4x+1$, and let $\theta$ be a root of $f$. Its discriminant is $229>0$ and it has no rational root, so $\Q(\theta)$ is a totally real cubic field. Put $E=\Q(\theta,i)$, a sextic CM field, and set
\begin{equation}\label{eq:beta}
 \beta=-3-3i+(1+2i)\theta+(1+i)\theta^2,\qquad
 \alpha=\beta/\bar\beta.
\end{equation}
Complex conjugation fixes $\theta$. Computing resultants with $f$ gives
\begin{align*}
 \Nm_{E/K}(\beta)&=-49,\\
 \Nm_{E/K}(t\bar\beta-\beta)
 &=-49t^3+(-65+112i)t^2+(65+112i)t+49.
\end{align*}
Multiplying the second polynomial by its conjugate and normalizing the leading coefficient gives
\begin{equation}\label{eq:examplepoly}
 Q(t)=t^6+\frac{130}{49}t^5+\frac{10399}{2401}t^4
 +\frac{11836}{2401}t^3+\frac{10399}{2401}t^2+\frac{130}{49}t+1.
\end{equation}
The calculations can be verified directly using the determinant of the multiplication matrix of $\beta$ (respectively $t\bar\beta-\beta$) on $E$ over $K$ in the basis $1,\theta,\theta^2$, reducing $\theta^3=4\theta-1$.

The discriminant of $f$ is prime to $7$ and
\[
 f(x)\equiv(x-4)(x^2+4x+5)\pmod7,
\]
with the quadratic factor irreducible. As $7$ is inert in $\Q(i)$, the local decomposition \eqref{eq:local} holds and the three places of $E$ above $7$ have degree two.

All conjugates of $\alpha$ have complex absolute value one, and the norm computation shows that $\alpha$ is a unit away from $7$. The ordinary $7$-adic valuations of the coefficients of \eqref{eq:examplepoly}, from constant to leading, are
\[
 (0,-2,-4,-4,-4,-2,0).
\]
The Newton polygon has slopes $-2,0,2$, each of horizontal length two. For $q=7^4$ the normalized valuations of the six conjugates, counted with multiplicity, are therefore $-1/2,0,1/2$, each twice. The degree argument in the proof of Theorem~\ref{thm:local} gives $\Q(\alpha^j)=E$ for all $j\geq1$, proving in particular that $Q$ is irreducible. The two negative-slope roots form one irreducible local factor. Hence \cite[Theorem 1.3]{Ito} realizes this specific polynomial after taking the powers of its roots prescribed by a finite extension of $\F_{7^4}$. Already $\Nm_{E/K}(\alpha)=1$ since $\Nm_{E/K}(\beta)=-49$.
\end{example}

\begin{example}[Two more quadratic fields]\label{ex:eleven}
Keep $F_0=\Q(\theta)$ from Example~\ref{ex:seven}. For $K=\Q(\sqrt{-11})$, the prime $7$ is inert since $-11\equiv3\bmod 7$ is a nonsquare. Thus $F_0K$ satisfies \eqref{eq:local} at $7$. This gives an example beyond the Gaussian and Eisenstein fields.

For a ramified example take $p=229$ and $K=\Q(\sqrt{-229})$. We have
\[
 f(x)\equiv(x-29)^2(x+58)\pmod{229},\qquad
 107^2\equiv-1\pmod{229}.
\]
The simple root lifts to $\Q_{229}$. The discriminant of the remaining quadratic factor differs from $\operatorname{disc}(f)=229$ by a nonzero square, by the discriminant formula for a product. Its root field is therefore $\Q_{229}(\sqrt{229})$. Since $-1$ is a square in $\Q_{229}$, this is $K_{229}$, a ramified quadratic field. Theorem~\ref{thm:local} applies to $F_0K$ in characteristic $229$.
\end{example}

\subsection{An explicit nonneat K3 surface in characteristic three}\label{subsec:three}
The following example gives a surface equation and the precise extension at which the two exceptional cubic classes appear. We use a double plane branched along six lines, a family also used for Frobenius computations by Elsenhans and Jahnel \cite[Example 8.5]{EJ}.

\begin{proposition}\label{prop:charthree}
Write $\F_9=\F_3(i)$ with $i^2=-1$. Let $X$ be the minimal resolution of the double plane over $\F_9$ given by
\begin{equation}\label{eq:double}
 w^2=xyz(x+y+z)G(x,y,z),\qquad
 G=(x-iy)^2-(1+i)\bigl(y+(1+i)z\bigr)^2.
\end{equation}
Then $\rho(X)=16$, $h=2$, and $X$ is nonneat. The normalized transcendental polynomial over $\F_9$ is
\begin{equation}\label{eq:qthree}
 Q_3(t)=t^6-\frac23t^5-\frac19t^4+\frac43t^3-\frac19t^2-\frac23t+1.
\end{equation}
There are no transcendental cubic invariants over $\F_9$. The field $\F_{81}$ is stable for $X$, and over this field the invariant cubic space has dimension twelve with two-dimensional alternating part.
\end{proposition}
\begin{proof}
\emph{The surface.}
The norm of $1+i$ to $\F_3$ is $-1$, so $1+i$ is a nonsquare in $\F_9$. The two lines defined by $G$ are conjugate over $\F_9$ and meet at $(1-i:-1-i:1)$, off the four rational lines. The latter are in general position. An intersection of two rational lines on either conjugate line would lie on both, which is impossible. Thus there are fifteen distinct nodes, all rational over $\F_{81}$.

Blow up the plane at the nodes and denote the resulting surface by $B_0$. The strict transforms of the six lines form a disjoint smooth divisor linearly equivalent to $-2K_{B_0}$. The double cover $\pi:X\to B_0$ branched along this divisor is smooth and resolves \eqref{eq:double}. Its canonical bundle is trivial, and $\pi_*\mathcal O_X=\mathcal O_{B_0}\oplus\omega_{B_0}$ gives $H^1(X,\mathcal O_X)=0$ by rationality and Serre duality. The pullbacks of a line class and the fifteen exceptional divisors have diagonal intersection matrix with entries $2,-2,\ldots,-2$. Each exceptional curve is a double cover of a projective line branched at two distinct points, hence is geometrically rational. Its self-intersection is $-2$, so the resolution is minimal. These classes span a nondegenerate Frobenius-stable space of dimension sixteen.

\emph{Counting points.}
Let $W$ be its orthogonal complement in untwisted $H^2$, and let $\Phi$ be unnormalized geometric Frobenius over $\F_9$. For $m=1,2,3$ put $n=9^m$, and let $\chi_n$ be the quadratic character of $\F_n$, extended by zero. Set
\[
 f_0(x,y)=xy(x+y+1)G(x,y,1),\qquad
 S_m=\sum_{x,y\in\F_n}\chi_n(f_0(x,y)).
\]
The singular double plane has $n^2+n+1+S_m$ points, since the line at infinity lies in the branch divisor. Each rational node contributes $n$ further points on resolution, as the exceptional curve is a smooth conic over a finite field. If $b_m$ nodes are rational, the trace of $\Phi^m$ on the sixteen divisor classes is $n(1+b_m)$. The trace formula therefore gives $\Tr(\Phi^m|W)=S_m$.

Here are the counts of pairs for each character value. The trace is the number of positive values minus the number of negative values.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$n$ & $\chi_n=1$ & $\chi_n=0$ & $\chi_n=-1$ & $S_m$\\
\midrule
9   & 31     & 25   & 25     & 6\\
81  & 3110   & 395  & 3056   & 54\\
729 & 263359 & 2185 & 265897 & $-2538$\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, one may represent these fields by the respective irreducible polynomials $u^2+1$, $u^4+u+2$ and $u^6+u+2$ over $\F_3$. Either choice of $i$ gives the same counts by conjugation. The computation is as follows.
\begin{quote}\small
For each field choose $i$ with $i^2=-1$ and set $b=1+i$. Initialize $C(0)=C(1)=C(-1)=0$. For each ordered pair $(x,y)$ in the field compute
\[
 d=xy(x+y+1)\bigl((x-iy)^2-b(y+b)^2\bigr),\qquad
 s=d^{(n-1)/2}.
\]
Increment $C(s)$ by one. Return $C(1),C(0),C(-1)$ and $C(1)-C(-1)$.
\end{quote}

\emph{The spectrum.}
Newton's identities give the first three elementary symmetric functions of $\Phi|W$ as $6,-9,-972$. Thus the first three nonleading coefficients for $\Phi/9$ are $-2/3,-1/9,4/3$. The operator $\Phi/9$ is orthogonal in dimension six. Its characteristic polynomial is reciprocal or anti-reciprocal according to its determinant. The middle coefficient is nonzero, which rules out the anti-reciprocal case and proves \eqref{eq:qthree} on $W$.

Over the number field $K=\Q(\sqrt{-1})$, write $\iota=\sqrt{-1}$ and $a=(1+2\iota)/3$. Then $Q_3=P\bar P$, where
\[
 P(t)=t^3-at^2-\bar a t+1.
\]
Modulo $(5,\iota-2)$ the monic cubic $P$ becomes $t^3+t+1$, which has no root in $\F_5$. It is therefore irreducible over $K$. For any root $\lambda$ of $P$,
\[
 2\iota(\lambda^2-\lambda)=3\lambda^3-\lambda^2-\lambda+3.
\]
Since neither $0$ nor $1$ is a root, $\Q(\lambda)$ contains $K$ and has degree six. Thus $Q_3$ is irreducible. At the prime over $3$ the coefficient valuations of $P$, normalized by $v(3)=1$, are $0,-1,-1,0$. Its roots have valuations $-1,0,1$. The conjugate factor has the same slopes. Irreducibility and the nonzero valuations exclude every root of unity. Hence the sixteen divisor classes already exhaust the geometric N\'eron--Severi space over $\Q_\ell$, and the slopes normalized by $v(9)=1$ give $h=2$.

\emph{Stabilization.}
Since $\bar P(t)=t^3P(1/t)$, the three roots $\lambda_1,\lambda_2,\lambda_3$ of $P$ represent the reciprocal pairs. Their product is $-1$. A torsion monomial in these roots has exponent vector perpendicular to a permutation of $(-1,0,1)$ and to its cyclic translates, since the transitive Galois group of $P$ over $K$ contains a three-cycle. Its exponents must therefore be equal. All torsion in the generated group is $\{\pm1\}$, and no pair collapses on squaring. Over $\F_9$ a cubic monomial of eigenvalue one would have to use each representative once, or each inverse once, both of which give $-1$. Over $\F_{81}$ all divisor classes are defined and the squared roots generate a torsion-free group with the cubic relation. Proposition~\ref{prop:cubic} now gives the asserted dimensions.
\end{proof}

\begin{remark}[Quadratic twist]\label{rem:twist}
Multiplying the right side of \eqref{eq:double} by $1+i$ gives a quadratic twist. Its character sum is $(-1)^m S_m$ over $\F_{9^m}$, so its normalized polynomial is $Q_3(-t)$. The representatives $-\lambda_1,-\lambda_2,-\lambda_3$ have product one. The same valuation argument shows that the twist already has twelve transcendental cubic invariants over $\F_9$. The two surfaces become isomorphic over $\F_{81}$.
\end{remark}

\begin{corollary}[A restriction for six lines]\label{cor:sixlines}
Let $X$ be the resolution of a double plane branched along six geometric lines in general position over $\F_{p^b}$, with $p$ odd. If $\rho(X)=16$ and $X$ is nonneat, then the imaginary quadratic field of Theorem~\ref{thm:generators} is $\Q(i)$, $p\equiv3\bmod 4$, and $b$ is even. In particular, \eqref{eq:double} attains the smallest possible field size for such a surface in odd characteristic.
\end{corollary}
\begin{proof}
The sixteen divisor classes used above span $\NS(X_{\bar k})_\Q$ by the rank hypothesis, so its determinant has square class $2(-2)^{15}\equiv-1$ in $\Q^\times/\Q^{\times2}$. On the lift of Section~\ref{sec:mainproof}, the intersection form on the full second cohomology is unimodular of signature $(3,19)$ and thus has determinant $-1$. The rational transcendental form has square determinant. In \eqref{eq:form} this determinant has square class $d$, forcing $d=1$. The prime $p$ is nonsplit in $\Q(i)$ and odd, hence inert. All three completions in \eqref{eq:threeplaces} are therefore unramified.

For a normalized transcendental eigenvalue $\lambda$ over the original field, $\Q(\lambda)$ contains the degree-six stable field $\Q(\lambda^j)$ for a sufficiently divisible $j$. Since the original polynomial has degree six, the fields coincide. At a place with positive slope the valuation normalized by $v(p)=1$ satisfies $v(\lambda)=b/2$. Unramifiedness makes this an integer, so $b$ is even.
\end{proof}

\subsection{An elliptic K3 surface in characteristic two}\label{subsec:two}

\begin{proposition}\label{prop:chartwo}
Let $X/\F_2$ be the smooth relatively minimal elliptic surface over $\mathbf P^1$ with section and generic fiber
\begin{equation}\label{eq:elliptic}
 y^2+xy+t^3y=x^3+t^7+t^3+t+1.
\end{equation}
Then $X$ is a nonneat K3 surface with $\rho(X)=16$ and $h=2$. Its normalized transcendental polynomial over $\F_2$ is
\begin{equation}\label{eq:qtwo}
 Q_2(z)=z^6-z^5+\tfrac12 z^4+\tfrac12 z^2-z+1.
\end{equation}
The stable root field contains $\Q(\sqrt{-5})$, in which $2$ ramifies. There are no transcendental cubic invariants over $\F_2$. The field $\F_4$ is stable for $X$, with invariant dimensions twelve in the tensor cube and two in the exterior cube.
\end{proposition}

\begin{proof}
\emph{The fibers.}
At finite places the Weierstrass equation has $c_4=1$ and
\[
 \Delta=t^{12}+t^9+t^7+t^3+t+1
        =(t+1)^5(t^2+t+1)^2(t^3+t^2+1).
\]
It is minimal there, with one geometric singular fiber of type $\mathrm I_5$, two of type $\mathrm I_2$ and three of type $\mathrm I_1$. At infinity set $s=1/t$, $x'=s^4x$, $y'=s^6y$. The nonzero Weierstrass coefficients are
\[
 a_1=s^2,\qquad a_3=s^3,\qquad a_6=s^5+s^9+s^{11}+s^{12}.
\]
Since $\min_i v_s(a_i)/i=5/6$, the equation is minimal of type $\mathrm{II}^*$ by \cite[Theorem 1]{DD}. The discriminant has order $12$ at infinity, including the wild contribution. Thus the minimal discriminant has degree $24$, giving $\chi(\mathcal O_X)=2$. The canonical bundle formula over $\mathbf P^1$ gives $\omega_X\simeq\mathcal O_X$ and hence $H^1(X,\mathcal O_X)=0$ by Serre duality. For these elliptic surface formulas see \cite[Sections 4, 6 and 8]{SS}. Thus $X$ is a K3 surface.

\emph{Counting on the Weierstrass model.}
The fiber, zero section and components disjoint from the section span a nondegenerate subspace of rank $2+8+4+2=16$, with root lattices $E_8$, $A_4$ and $A_1^{\oplus2}$. Let $W$ be its orthogonal complement in untwisted $H^2$ and let $\Phi$ denote geometric Frobenius over $\F_2$. For $n=2^m$ write $A_m$ for the number of affine triples $(t,x,y)\in\F_n^3$ satisfying \eqref{eq:elliptic}. We claim that
\begin{equation}\label{eq:affinetrace}
 S_m:=\Tr(\Phi^m\mid W)=A_m-n^2.
\end{equation}
Indeed, the projective Weierstrass model contributes $A_m+n+(n+1)$ points, including the section at the $n$ finite parameters and the cuspidal cubic at infinity. Let $r_m$ count the geometric components disjoint from the section fixed by $\Phi^m$. Over each rational singular point of the model the exceptional curves form a tree of rational curves. Its $H^1$ vanishes and its $H^2$ is the permutation representation on the vertices with twist $(-1)$. Thus replacing the singular points by their exceptional curves adds $nr_m$ points in total, including for nonsplit fibers. The same components contribute $nr_m$ to the divisor trace and the fiber and section contribute $2n$. The trace formula gives
\[
 A_m+2n+1+nr_m=\#X(\F_n)=1+n^2+2n+nr_m+S_m,
\]
proving \eqref{eq:affinetrace}.

To reproduce the counts, use $\F_n=\F_2[u]/(f_m)$ with $f_m$ in the order
\[
 u,\quad u^2+u+1,\quad u^3+u+1,\quad u^4+u+1,\quad
 u^5+u^2+1,\quad u^6+u+1.
\]
For each $t,x$ run through all $y$ and count equality of $y^2+(x+t^3)y$ and $x^3+t^7+t^3+t+1$. In the table below the last row gives the elementary symmetric functions of $\Phi|W$ obtained by Newton's identities, starting with $e_0=1$.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$m$ & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
$A_m$ & 6 & 16 & 60 & 216 & 1096 & 4000\\
$S_m$ & 2 & 0 & $-4$ & $-40$ & 72 & $-96$\\
$e_m$ & 2 & 2 & 0 & 8 & 32 & 64\\
\bottomrule
\end{tabular}
\end{center}
Dividing $e_m$ by $2^m$ gives the elementary symmetric functions of $\Phi/2$, as in \eqref{eq:qtwo}.

\emph{The ramified quadratic field.}
Put $K=\Q(\sqrt{-5})$ and $a=(1+\sqrt{-5})/2$. We have $Q_2=P\bar P$ with
\[
 P(z)=z^3-az^2-\bar a z+1.
\]
Reduction at $(3,\sqrt{-5}-1)$ gives $z^3-z^2+1$, which has no root in $\F_3$, so $P$ is irreducible over $K$. For a root $\lambda$ of $P$,
\[
 (\lambda^2-\lambda)\sqrt{-5}=2\lambda^3-\lambda^2-\lambda+2.
\]
Neither $0$ nor $1$ is a root, so $\Q(\lambda)$ contains $K$ and $Q_2$ is irreducible. At the unique place above $2$ in $K$, the equality $a\bar a=3/2$ gives $v(a)=v(\bar a)=-1/2$ for $v(2)=1$. The Newton polygon gives the three valuations $-1/2,0,1/2$ for each cubic. Consequently no root is torsion, $W$ is the full transcendental part, $\rho(X)=16$ and $h=2$.

The roots of $P$ represent the reciprocal pairs and have product $-1$. As in Proposition~\ref{prop:charthree}, cyclically permuting their valuations shows that every torsion monomial has all three exponents equal. Thus the torsion subgroup is $\{\pm1\}$, no cubic product is one over $\F_2$, and the squared roots are distinct and generate a torsion-free group with a cubic relation. In particular $\Q(\lambda^2)=\Q(\lambda)$. All divisor classes are defined over $\F_4$. Indeed the $E_8$ diagram has no nontrivial automorphism, the $A_4$ diagram has automorphism group of order two, and the two $\mathrm I_2$ fibers are individually defined over $\F_4$, each with a unique component disjoint from the section. This proves stability and the dimensions follow from Proposition~\ref{prop:cubic}.
\end{proof}

\begin{remark}[Cubic classes over the prime field]\label{rem:twotwist}
Add $(x+t^3)^2$ to the right side of \eqref{eq:elliptic}. Over $\F_4$ the substitution $y\mapsto y+u(x+t^3)$, with $u^2+u=1$, identifies the two surfaces. For odd $m$ and fixed $t,x$ with $x+t^3\ne0$, dividing through by $(x+t^3)^2$ gives two Artin--Schreier equations whose right sides differ by $1$. Exactly one has solutions in $\F_{2^m}$, and it has two. If $x+t^3=0$, each equation has one solution. Hence the two affine counts sum to $2n^2$ for odd $m$, and agree for even $m$. Formula \eqref{eq:affinetrace} applies to both models, so the twist has polynomial $Q_2(-z)$. The three negated representatives now have product one. The twelve ordered tensors, with alternating part of dimension two, are therefore invariant already over $\F_2$.
\end{remark}

\Needspace{6\baselineskip}
\begin{corollary}\label{cor:allp}
For every prime $p$ there exists a nonneat K3 surface of geometric Picard number sixteen over a finite field of characteristic $p$.
\end{corollary}
\begin{proof}
For $p\geq5$ this is \cite[Example 5.10]{IIK25}. Propositions~\ref{prop:charthree} and~\ref{prop:chartwo} supply the two remaining characteristics.
\end{proof}

\Needspace{12\baselineskip}
\paragraph{The two realized fields.}
The examples give a direct check of the local criterion at the small primes. For $p=2,3$, let $\lambda$ be a root of $Q_p$ from \eqref{eq:qtwo} or \eqref{eq:qthree}, respectively. In both cases the stable field is $E=\Q(\lambda^2)=\Q(\lambda)$ and $E^+=\Q(u)$ with $u=\lambda+\lambda^{-1}$. Dividing $Q_p(\lambda)=0$ by $\lambda^3$ gives the following cubic equations, listed with their discriminants.
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
$p$ & $K$ & Equation for $u$ & Polynomial discriminant\\
\midrule
$2$ & $\Q(\sqrt{-5})$ & $2u^3-2u^2-5u+4=0$ & $2^2\cdot235$\\
$3$ & $\Q(i)$ & $9u^3-6u^2-28u+24=0$ & $48^2\cdot101$\\
\bottomrule
\end{tabular}
\end{center}
Each cubic has a simple root at zero modulo $p$. After lifting this root, the remaining quadratic factor has the same discriminant square class as the cubic. In $\Q_2$ the ratio $235/(-5)=-47$ is a square since it is $1$ modulo $8$. In $\Q_3$ the ratio $101/(-1)=-101$ is a square since it is $1$ modulo $3$. Thus in both rows the quadratic factor defines $K_p$, ramified in the first case and unramified in the second. This verifies \eqref{eq:local} directly. The general sufficiency of \eqref{eq:local} for a prescribed $E$ in characteristics two and three is left open.

\Needspace{9\baselineskip}
\section{Motivic consequences and their limits}\label{sec:motives}
We distinguish the algebraic retraction on cohomology from a splitting modulo rational equivalence. We use contravariant Chow motives with rational coefficients and write $h(Y)$ for the motive of a smooth projective variety $Y/k$. Write $\Beilinson(Y)$ for equality of rational and numerical equivalence with rational coefficients after every finite extension, and $\Parshin(Y)$ for the vanishing
\[
 K_j(Y_{k'})_{\Q}=0\qquad(j>0,\ k'/k\text{ finite}).
\]
The following application of the results of Geisser and Kahn \cite{Geisser,Kahn} uses their formulation in \cite[Theorem 10.10]{Ivorra}.

\begin{proposition}[Consequence of finite-dimensionality]\label{prop:eliminate}
Suppose $Y/k$ has semisimple Frobenius on $\ell$-adic cohomology, satisfies $\Tate(Y)$, and $h(Y)$ is Kimura finite-dimensional. Then $\Beilinson(Y)$ and $\Parshin(Y)$ hold.
\end{proposition}
\begin{proof}
Work over any finite extension. In complementary degrees the invariant spaces pair perfectly by semisimplicity. Surjectivity of the two cycle maps therefore identifies the dimension of the invariants in degree $2c$ with the rank of codimension-$c$ cycles modulo numerical equivalence. Indeed, rational cycles giving bases of the invariant spaces have an invertible rational intersection matrix, and a cycle pairing trivially with the complementary basis has zero class. By purity and semisimplicity this rank is the order of the pole of the zeta function at $s=c$, giving the strong Tate conjecture required in \cite[Section 10.1 and Theorem 10.10]{Ivorra}. Kimura finite-dimensionality persists under base change, so the cited theorem gives both assertions over the chosen extension.
\end{proof}

\begin{corollary}\label{cor:parshin}
Let $X$ be a K3 surface over a finite field with $\rho(X)\geq16$. If its rational Chow motive is Kimura finite-dimensional, then $\Beilinson(X^m)$ and $\Parshin(X^m)$ hold for every $m\geq1$.
\end{corollary}
\begin{proof}
Corollary~\ref{cor:high} gives $\Tate(X^m)$. Frobenius semisimplicity and Kimura finite-dimensionality persist under tensor powers, so Proposition~\ref{prop:eliminate} applies.
\end{proof}

\subsection{The remaining summand}\label{subsec:residual}
On the locus of Theorem~\ref{thm:exterior} the degree-one retraction isolates the obstruction to finite-dimensionality. The argument uses nilpotence only on an abelian motive. Compare the splitting in the proof of \cite[Theorem 5.2, pp.~999--1000]{Kahn}.

\begin{proposition}\label{prop:residual}
Under the hypotheses of Theorem~\ref{thm:exterior}, there exists a finite extension $k'/k$ over which the rational Chow motive of $X$ decomposes as
\[
 h(X_{k'})\simeq C_X\oplus M_{\mathrm{res}},
\]
where $C_X$ is of abelian type and $M_{\mathrm{res}}$ has zero $\ell$-adic realization for every $\ell\ne p$. The following are equivalent over $k'$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
\item The motive $h(X_{k'})$ is Kimura finite-dimensional.
\item $M_{\mathrm{res}}=0$.
\item Every numerically trivial class in $\CH^2(X_{k'}\times X_{k'})_{\Q}$ is zero.
\end{enumerate}
\end{proposition}
\begin{proof}
Enlarge the field so that the correspondences of Section~\ref{sec:clifford} and the divisor classes in \eqref{eq:projector} are defined. Suppress $k'$ from the notation.

Let $M=t_2(X)(1)$ be the normalized transcendental surface motive, using the projector \eqref{eq:projector}. The construction for $n=1$ gives Chow correspondences $f:M\to N$ and $g:N\to M$, where $N=h^1(A_0)^\vee\otimes h^1(A_0)$ is of abelian type and $gf$ realizes the identity. Let $u=fg\in\End(N)$. Its realization is idempotent, so $(u^2-u)^s=0$ for some $s$ by Kimura nilpotence \cite{Kimura} on $N$. The Chinese remainder theorem gives a polynomial $b(t)\in\Q[t]$ congruent to zero modulo $t^s$ and to one modulo $(t-1)^s$. Then $e=b(u)$ is an actual idempotent on $N$ with the same realization as $u$, and $u$ restricts to an invertible endomorphism of $N'=eN$ (with inverse a polynomial in that restriction).

Write $i:N'\to N$ and $p':N\to N'$ for the inclusion and projection, so $ip'=e$ and $p'i=1$. The maps $p'f:M\to N'$ and $gi(u|_{N'})^{-1}:N'\to M$ have composite the identity on $N'$, since $p' f g i=p' u i=u|_{N'}$. They split off $N'$ from $M$. On realizations $H(f)$ identifies $H(M)$ with $H(N')$, since $H(gf)=1$ and $H(e)=H(fg)$. Thus the complementary motive has zero realization at every $\ell\ne p$. Untwist and adjoin the Tate summands of $h(X)$ to get the claimed decomposition.

If $M_{\mathrm{res}}$ is finite-dimensional its identity, having zero realization and hence numerically trivial, is nilpotent by \cite{Kimura}. An identity is nilpotent only on the zero object. Conversely, if $M_{\mathrm{res}}=0$, the entire motive is of abelian type and is finite-dimensional.

The identity of the complementary summand is a numerically trivial projector represented by a codimension-two correspondence on the square. Thus (iii) implies (ii). Conversely, if the residual summand vanishes, finite-dimensionality passes to the square. Proposition~\ref{prop:eliminate} and the square theorem \cite[Theorem 10.1]{IIK} give (iii).
\end{proof}

The Tate assertions of Theorem~\ref{thm:main} are unconditional. The decomposition above leaves open the vanishing of $M_{\mathrm{res}}$, and the Beilinson and Parshin assertions in Corollary~\ref{cor:parshin} retain their finite-dimensionality hypothesis.

\Needspace{16\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, finite-field point counts, and revision of the exposition.
The author is responsible for independently reviewing and verifying the
mathematical statements, proofs, and references, and for the final content
of the manuscript.


\begin{thebibliography}{99}
\bibitem{AFV} S.~Arango-Pi\~neros, S.~Frengley and S.~Vemulapalli, Galois groups of simple abelian varieties over finite fields and exceptional Tate classes, preprint, 2025. \href{https://arxiv.org/abs/2505.09589}{arXiv:2505.09589}.
\bibitem{DeligneK3} P.~Deligne, La conjecture de Weil pour les surfaces K3, \emph{Invent. Math.} \textbf{15} (1972), 206--226.
\bibitem{DM} C.~Deninger and J.~Murre, Motivic decomposition of abelian schemes and the Fourier transform, \emph{J. Reine Angew. Math.} \textbf{422} (1991), 201--219.
\bibitem{DD} T.~Dokchitser and V.~Dokchitser, A remark on Tate's algorithm and Kodaira types, \emph{Acta Arith.} \textbf{160} (2013), 95--100. \href{https://doi.org/10.4064/aa160-1-6}{doi:10.4064/aa160-1-6}.
\bibitem{DKZ} T.~Dupuy, K.~S.~Kedlaya and D.~Zureick-Brown, Angle ranks of abelian varieties, \emph{Math. Ann.} \textbf{389} (2024), 169--185. \href{https://doi.org/10.1007/s00208-023-02633-7}{doi:10.1007/s00208-023-02633-7}.
\bibitem{EJ} A.-S.~Elsenhans and J.~Jahnel, On the component group of the algebraic monodromy group of a K3 surface, \emph{J. Algebra} \textbf{646} (2024), 294--325. \href{https://doi.org/10.1016/j.jalgebra.2024.02.005}{doi:10.1016/j.jalgebra.2024.02.005}.
\bibitem{Floccari2024} S.~Floccari, Sixfolds of generalized Kummer type and K3 surfaces, \emph{Compos. Math.} \textbf{160} (2024), 388--410. \href{https://doi.org/10.1112/S0010437X23007625}{doi:10.1112/S0010437X23007625}.
\bibitem{Floccari} S.~Floccari, K3 surfaces associated with varieties of generalized Kummer type, \emph{Geom. Topol.} \textbf{30} (2026), 1129--1154. \href{https://doi.org/10.2140/gt.2026.30.1129}{doi:10.2140/gt.2026.30.1129}. Numbering follows \href{https://arxiv.org/abs/2501.02315}{arXiv:2501.02315}.
\bibitem{Fulton} W.~Fulton, \emph{Intersection Theory}, second ed., Ergebnisse der Mathematik und ihrer Grenzgebiete, vol.~2, Springer, 1998.
\bibitem{Geisser} T.~Geisser, Tate's conjecture, algebraic cycles and rational $K$-theory in characteristic $p$, \emph{K-Theory} \textbf{13} (1998), 109--122.
\bibitem{Ito} K.~Ito, Unconditional construction of K3 surfaces over finite fields with given L-function in large characteristic, \emph{Manuscripta Math.} \textbf{159} (2019), 281--300. \href{https://arxiv.org/abs/1612.05382}{arXiv:1612.05382}.
\bibitem{ItoCM} K.~Ito, On the supersingular reduction of K3 surfaces with complex multiplication, \emph{Int. Math. Res. Not. IMRN} \textbf{2020} (2020), no.~20, 7306--7346. \href{https://doi.org/10.1093/imrn/rny210}{doi:10.1093/imrn/rny210}.
\bibitem{IIK} K.~Ito, T.~Ito and T.~Koshikawa, CM liftings of K3 surfaces over finite fields and their applications to the Tate conjecture, \emph{Forum Math. Sigma} \textbf{9} (2021), e29. \href{https://doi.org/10.1017/fms.2021.24}{doi:10.1017/fms.2021.24}.
\bibitem{IIK25} K.~Ito, T.~Ito and T.~Koshikawa, The Hodge standard conjecture for self-products of K3 surfaces, \emph{J. Algebraic Geom.} \textbf{34} (2025), 299--330. \href{https://doi.org/10.1090/jag/840}{doi:10.1090/jag/840}. Numbering follows \href{https://arxiv.org/abs/2206.10086v1}{arXiv:2206.10086v1}.
\bibitem{Ivorra} F.~Ivorra, Finite dimensional motives and applications following S.-I.~Kimura, P.~O'Sullivan and others, expanded lecture notes, IH\'ES--Universit\'e Paris~11 summer school, \href{https://perso.univ-rennes1.fr/florian.ivorra/IHESLecture.pdf}{available online}.
\bibitem{Kahn} B.~Kahn, \'Equivalences rationnelle et num\'erique sur certaines vari\'et\'es de type ab\'elien sur un corps fini, \emph{Ann. Sci. \'Ecole Norm. Sup.} (4) \textbf{36} (2003), 977--1002. \href{https://doi.org/10.1016/j.ansens.2003.02.002}{doi:10.1016/j.ansens.2003.02.002}.
\bibitem{KMP} B.~Kahn, J.~P.~Murre and C.~Pedrini, On the transcendental part of the motive of a surface, in \emph{Algebraic Cycles and Motives}, 2007, pp.~143--202. \href{https://doi.org/10.1017/CBO9781107325968.009}{doi:10.1017/CBO9781107325968.009}.
\bibitem{KatzMessing} N.~M.~Katz and W.~Messing, Some consequences of the Riemann hypothesis for varieties over finite fields, \emph{Invent. Math.} \textbf{23} (1974), 73--77. \href{https://doi.org/10.1007/BF01405203}{doi:10.1007/BF01405203}.
\bibitem{Kimura} S.-I.~Kimura, Chow groups are finite dimensional, in some sense, \emph{Math. Ann.} \textbf{331} (2005), 173--201.
\bibitem{Kunnemann} K.~K\"unnemann, A Lefschetz decomposition for Chow motives of abelian schemes, \emph{Invent. Math.} \textbf{113} (1993), 85--102.
\bibitem{LZ} H.~W.~Lenstra, Jr. and Yu.~G.~Zarhin, The Tate conjecture for almost ordinary abelian varieties over finite fields, in \emph{Advances in Number Theory}, Oxford University Press, 1993, pp.~179--194.
\bibitem{Milne} J.~S.~Milne, On the Tate and Standard Conjectures over Finite Fields, author's version dated 23 July 2019, \href{https://www.jmilne.org/math/articles/TFF.pdf}{available online}.
\bibitem{Milne2026} J.~S.~Milne, On the Hodge, Tate, and standard conjectures for abelian varieties, report, version 3, 4 December 2026, \href{https://hexagonmath.org/2611.00244v3}{Hexagon 2611.00244v3}.
\bibitem{NygaardOgus} N.~Nygaard and A.~Ogus, Tate's conjecture for K3 surfaces of finite height, \emph{Ann. of Math.} \textbf{122} (1985), 461--507. \href{https://doi.org/10.2307/1971327}{doi:10.2307/1971327}.
\bibitem{CliffordNote} OpenAI, Algebraic Kuga--Satake correspondences and Hodge conjectures on a K3 quadratic locus, working manuscript, 30 September 2026, \href{https://github.com/openai/math/blob/main/preprints/Algebraic-Kuga-Satake-correspondences-and-Hodge-conjectures-on-a-K3-quadratic-locus-September-30-2026/paper.pdf}{repository manuscript} (accessed 15 December 2026), Proposition 2.1.
\bibitem{OpenAICM} OpenAI, The rational Hodge conjecture for CM abelian varieties, preprint, 6 October 2026, \href{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{repository manuscript} (accessed 15 December 2026).
\bibitem{SS} M.~Sch\"utt and T.~Shioda, Elliptic surfaces, in \emph{Algebraic Geometry in East Asia---Seoul 2008}, Adv. Stud. Pure Math. \textbf{60} (2010), 51--160. \href{https://arxiv.org/abs/0907.0298}{arXiv:0907.0298}.
\bibitem{SerreTate} J.-P.~Serre and J.~Tate, Good reduction of abelian varieties, \emph{Ann. of Math.} \textbf{88} (1968), 492--517.
\bibitem{Taelman} L.~Taelman, K3 surfaces over finite fields with given L-function, \emph{Algebra Number Theory} \textbf{10} (2016), 1133--1146. \href{https://doi.org/10.2140/ant.2016.10.1133}{doi:10.2140/ant.2016.10.1133}.
\bibitem{Tate} J.~Tate, Endomorphisms of abelian varieties over finite fields, \emph{Invent. Math.} \textbf{2} (1966), 134--144.
\bibitem{VanHoftenSempliner} P.~van Hoften and J.~Sempliner, The Hodge conjecture for CM abelian varieties, preprint, 2026, \href{https://hexagonmath.org/2610.00259v2}{Hexagon 2610.00259v2}.
\bibitem{Varesco} M.~Varesco, The Hodge conjecture for powers of K3 surfaces of Picard number 16, \emph{Michigan Math. J.}, \href{https://doi.org/10.1307/mmj/20236349}{doi:10.1307/mmj/20236349}. \href{https://arxiv.org/abs/2203.09778}{arXiv:2203.09778}.
\bibitem{Yang} Z.~Yang, The Tate conjecture for motivic endomorphisms of K3 surfaces over finite fields, \href{https://arxiv.org/abs/2110.01350}{arXiv:2110.01350}, 2021.
\bibitem{YuYui} J.-D.~Yu and N.~Yui, K3 surfaces of finite height over finite fields, \emph{J. Math. Kyoto Univ.} \textbf{48} (2008), 499--519.
\bibitem{Zarhin} Yu.~G.~Zarhin, The Tate conjecture for powers of ordinary K3 surfaces over finite fields, \emph{J. Algebraic Geom.} \textbf{5} (1996), 151--172.
\bibitem{Zarhin2015} Yu.~G.~Zarhin, Eigenvalues of Frobenius endomorphisms of abelian varieties of low dimension, \emph{J. Pure Appl. Algebra} \textbf{219} (2015), 2076--2098. \href{https://doi.org/10.1016/j.jpaa.2014.07.024}{doi:10.1016/j.jpaa.2014.07.024}.
\end{thebibliography}
\end{document}